\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={A Polynomial Separation for Adaptive Fourier-Overlap Parity Decision Trees},pdfauthor={Yuran Xiu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\wt}{\widehat}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\artifactroot}{\path{research/three-more-tcs-2026-10-14/02-adaptive-parity/}}

\title{A Polynomial Separation for Adaptive Fourier-Overlap\protect\\ Parity Decision Trees}
\author{Yuran Xiu}
\date{October 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Consider the parity decision tree rule that, at every nonconstant restriction,
queries a nonzero character maximizing the intersection of the current Fourier
support with its translate. We construct an explicit infinite family for which
every adaptive policy obeying this rule has polynomial worst-case depth,
although an unrestricted parity decision tree has logarithmic depth. For every
$\ell\geq1$, let $R=2^\ell$. Our function has
$n=4\ell-1+R^2\ell+R$ input bits and exactly
$k=R^6-R^5+R$ nonzero Fourier coefficients. Every history-dependent maximizing
policy terminates and computes the function, but has a feasible path of length
at least $R>k^{1/6}$; an explicit unrestricted tree has depth at most
$5\ell\leq\log_2 k$. The construction places one pointer behind each cell of a
finite-field affine partition, with all pointers accessing a shared data table.
After any sequence of equal-answer table comparisons, exact signed Fourier
coefficients force every maximizing query to compare two remaining table
blocks. This invariant accommodates all tie choices and all resulting table
partitions. The complete separation, including the specified polynomial-field
representation and the existence of every operational policy's finite run, has
been checked in Lean. The result concerns this particular support-overlap rule;
it is not a lower bound against arbitrary parity decision trees.
\end{abstract}

\section{Introduction}

A parity decision tree may query the parity of any subset of the input bits.
One approach to constructing shallow trees for a Fourier-sparse Boolean
function is to fold many supported characters together at each query. If $S$
is the current Fourier support, the number of ordered endpoints that fold in
direction $\gamma\neq0$ is
\[
  C_S(\gamma)=|S\cap(S+\gamma)|.
\]
Choosing a direction with maximum $C_S(\gamma)$ is a natural local rule. Its
behavior is inherently adaptive: after an answer, coefficients combine with
signs, some sums vanish, and the next score must be evaluated on the resulting
function. A bound on the initial support alone does not control that process.

We give a separation that survives this adaptivity. Every maximizing choice,
including any dependence on the entire preceding query-answer history, has a
long feasible branch. At the same time, reading an address and then a pointer
computes the same function with few queries.

\begin{theorem}[Main result]\label{thm:main}
For every integer $\ell\geq1$, put $R=2^\ell$ and
$n=4\ell-1+R^2\ell+R$. There is an explicitly specified function
$f_\ell:\F_2^n\to\{-1,1\}$ with Fourier sparsity
\begin{equation}\label{eq:main-k}
  k_\ell=R^6-R^5+R
\end{equation}
such that the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every policy that queries an intrinsically nonzero character of maximum
current support-overlap at each nonconstant restriction has a unique finite
decision tree run, which computes $f_\ell$.
\item For every such policy, that tree has a feasible path of length at least
$R>k_\ell^{1/6}$. The bound permits every history-dependent tie rule and every
choice of affine coordinates on the current domain.
\item An explicit unrestricted parity decision tree computes $f_\ell$ with
depth at most $5\ell\leq\log_2 k_\ell$.
\end{enumerate}
Furthermore, $k_\ell\to\infty$ as $\ell\to\infty$.
\end{theorem}

The adjective ``intrinsically'' excludes a parity that is constant on the
current affine domain, even if its ambient coefficient vector is nonzero.
The precise operational rule is defined in Section~\ref{sec:rule}. In
particular, the algorithm stops exactly when the restricted function is
constant. A singleton Fourier support need not be constant, so it is not an
alternative stopping condition.

\paragraph{Relation to earlier work.}
Tsang, Wong, Xie, and Zhang~\cite{TWXZ13} study Fourier sparsity and spectral
norm in parity decision tree constructions. Their coefficient-based methods
should be distinguished from the support-cardinality maximization rule
analyzed here. Mande and Sanyal~\cite{MS20} develop a folding approach and
formulate a structural conjecture about the abundance of folding pairs.
Hatami, Hosseini, Lovett, and Ostuni~\cite{HHLO24} refute two proposed additive
structure conjectures. Their Theorem~8 bounds intersections of translates of
the initial support of a constructed function; that statement itself does not
quantify over the current supports along every adaptive execution.

Tarannikov~\cite{Tar26} constructs a stronger initial-support example using an
affine partition obtained from a linear spread. Section~4 of that work
separates an inheritance assumption under restrictions from an adaptive depth
claim. We use the finite-field spread geometry behind that partition, and give
its required properties explicitly below. Addressing and table indirection
are standard construction ideas. The contribution here is their composition
with a shared table and the exact current-spectrum argument that forces
comparisons after every possible sequence of table merges. We make no claim
that the affine partition or the elementary Fourier identities are new.
The theorem is a limitation of the specified maximum-overlap rule. It neither
refutes the XOR log-rank conjecture nor establishes a limitation of all
algorithms described as greedy.

\paragraph{Proof mechanism.}
The address selects one of $N=R^2$ cells. Each cell has an independent
$\ell$-bit pointer, and the selected pointer addresses a common table of $R$
data bits. Along a branch that always answers a comparison by equality, the
current table is described by an arbitrary partition into $r$ blocks. We
compute the signed Fourier coefficients for every such partition. The
finite-field geometry bounds every query with a nonzero address or pointer
component. Meanwhile, the fact that the block indicators sum to one forces
some pair of their nonconstant Fourier supports to overlap substantially.
That pair gives a strictly better table-comparison score. Thus all maximizers
are comparisons, equality merges the chosen pair, and the argument repeats
until only one nonconstant data bit remains.

\section{Fourier conventions and the operational rule}\label{sec:rule}

For a finite-dimensional binary vector space $V$, let $V^*$ denote its dual.
For $\alpha\in V^*$, write $\chi_\alpha(x)=(-1)^{\alpha(x)}$. The normalized
Fourier transform of $g:V\to\R$ is
\[
 \wt g(\alpha)=\frac1{|V|}\sum_{x\in V}g(x)\chi_\alpha(x),\qquad
 S(g)=\{\alpha\in V^*: \wt g(\alpha)\neq0\}.
\]
The zero character belongs to $S(g)$ exactly when its coefficient is nonzero.
Character orthogonality gives Fourier inversion
$g=\sum_\alpha\wt g(\alpha)\chi_\alpha$. Indeed, a nonzero character sums to
zero by pairing $x$ with $x+x_0$ for any $x_0$ at which that character is $-1$.
Applying this identity to the difference of two characters yields the
orthogonality formula and inversion.

For $\gamma\in V^*$ define
\begin{equation}\label{eq:score}
 C_g(\gamma)=|S(g)\cap(S(g)+\gamma)|.
\end{equation}
For $\gamma\neq0$, this is twice the number of unordered supported pairs
whose sum is $\gamma$. Thus the ordered-endpoint and unordered-pair
conventions give exactly the same maximizing queries.

A current domain is a nonempty affine subspace $D$ of the original input
space. Choose an affine bijection $\phi:V\to D$, and put $g=f\circ\phi$.
Every ambient parity restricted to $D$ has the form $\gamma(x)+c$ in this
chart. It is \emph{intrinsically nonzero} if $\gamma\neq0$. The constant $c$
changes the names of its two answers, but not its score.

\begin{lemma}[Coordinate invariance]\label{lem:chart}
The maximum-overlap rule is independent of the affine chart. Every intrinsic
character is the linear part of an ambient parity restricted to $D$.
\end{lemma}
\begin{proof}
Two charts differ by $x=By+t$, where $B$ is an invertible linear map. If
$h(y)=g(By+t)$, then a change of variables gives
\[
 \wt h(B^*\alpha)=(-1)^{\alpha(t)}\wt g(\alpha),
\]
where $B^*\alpha=\alpha\circ B$. Hence $S(h)=B^*S(g)$ and
$C_h(B^*\gamma)=C_g(\gamma)$. This is a bijection between nonzero
characters and preserves all ties. Finally, a linear functional on the
direction space of $D$ extends to the ambient space by extending a basis and
assigning arbitrary values on the added basis vectors. Its value on the
translation of $D$ contributes only the constant $c$.
\end{proof}

\begin{definition}[Maximizing policy]\label{def:policy}
A maximizing policy assigns, to every finite history of ambient queries and
answers and every nonempty current affine domain on which $f$ is nonconstant,
an ambient parity whose intrinsic character is nonzero and maximizes
\eqref{eq:score} for the actual current restriction. Its run outputs the
constant value at a constant domain; otherwise it makes the assigned query
and continues on each answer domain with the extended history.
\end{definition}

The score in this definition uses the support of the actual restricted
function, after adding coefficients and performing all cancellations.
The policy may use the entire history to choose among ties. No fixed order
of maximizing directions is imposed.

\begin{lemma}[Existence, termination, and uniqueness]\label{lem:termination}
For every Boolean function on a finite binary cube, maximizing policies exist.
Every such policy has a unique finite run from any nonempty affine domain.
The run computes the restricted function and has depth strictly less than
the cardinality of that domain.
\end{lemma}
\begin{proof}
At a nonconstant domain, a chart has at least two points, so its dual has a
nonzero character. The finite nonempty set of nonzero characters has a
maximum score. Lemma~\ref{lem:chart} extends any maximizer to an ambient
query, so policies can be defined at every required state.

For an intrinsically nonzero query $\gamma$, choose $x_0$ with
$\gamma(x_0)=1$. Translation by $x_0$ interchanges the two intrinsic answer
fibers. Both fibers are therefore nonempty proper affine subspaces. This
remains true after any answer-label shift. Their cardinalities are strictly
smaller than that of the current domain.

Strong induction on domain cardinality now constructs the run. A constant
domain gives its uniquely determined constant leaf. At a nonconstant domain,
the policy specifies a single query and induction constructs both subtrees.
If the child domains have sizes $d_0,d_1<d$, the induction hypothesis gives
child depths at most $d_0-1,d_1-1$, and the new depth is at most
$\max(d_0,d_1)<d$. The two domains partition the parent, so the resulting
tree computes the function on the parent. Uniqueness follows by the same
induction: the constant value or the policy's query is fixed, and both
subtrees are unique. The proof also covers a singleton domain and a
zero-dimensional chart. It does not require the maximum score to be positive.
\end{proof}

\section{A specified finite-field address partition}\label{sec:field}

Fix $\ell\geq1$ and set
\[
 R=2^\ell,\qquad q=2\ell,\qquad N=2^q=R^2,\qquad m=2q-1=4\ell-1.
\]
We first specify the field and all its coordinates, so that no favorable
choice of a field representation is part of the construction.

For $c=(c_0,\ldots,c_{q-1})\in\F_2^q$, put
\[
 L_c(X)=\sum_{a=0}^{q-1}c_aX^a,\quad
 P_c(X)=X^q+L_c(X),\quad
 \operatorname{code}(c)=\sum_{a=0}^{q-1}c_a2^a.
\]
Order the vectors by their integer codes and let $p_q$ be the first
irreducible polynomial among the $P_c$.

\begin{lemma}[Explicit polynomial selection]\label{lem:poly}
The polynomial $p_q$ is specified by a terminating finite search using binary
coefficient arithmetic. It is monic irreducible of degree $q$.
\end{lemma}
\begin{proof}
For a candidate $P_c$, enumerate all $a,b\in\F_2^q$ and test whether
$L_aL_b=P_c$. Each test compares coefficients at degrees $0,\ldots,2q$,
with product coefficient
\[
  [X^s](L_aL_b)=\sum_{\substack{0\leq i,j<q\\i+j=s}}a_i b_j
  \quad\text{in }\F_2.
\]
This coefficient range covers both polynomials, since
$\deg(L_aL_b)\leq2q-2$ when the product is nonzero and $\deg P_c=q$.
Accept a candidate precisely when none of these products equals it.

If $P_c$ is reducible, it factors into two nonunits. Since $P_c$ is nonzero
of degree $q$, these factors have positive degrees summing to $q$; both
degrees are less than $q$, so the factors occur as $L_a,L_b$ in the test.
Conversely, if $P_c=L_aL_b$ and $P_c$ were irreducible, one factor would be
a unit. The other would then have degree $q$, contradicting its degree
being less than $q$. Thus acceptance is equivalent to irreducibility.

For completeness, the standard existence of a field with $2^q$ elements
can be seen by taking the splitting field of $X^{2^q}-X$ over $\F_2$.
Its roots form a field: Frobenius preserves sums and products, and nonzero
roots are closed under inversion. The derivative is $-1$, so there are
exactly $2^q$ distinct roots. A finite subgroup of a field's multiplicative
group is cyclic. One elementary justification is to let $e$ be its exponent:
in a finite abelian group there is an element of order $e$, by taking for
each prime an element whose order has maximal prime-power part and multiplying
these coprime-order parts. All group elements are roots of $X^e-1$, so the
root bound forces the group size to be at most $e$, and hence equal to $e$.
Choose a multiplicative generator of the root field. It generates that
field over $\F_2$, and its minimal polynomial is monic irreducible of degree
$q$. Thus some candidate passes the test. Scanning the finite ordered list
and stopping at its first accepted member defines $p_q$ and terminates.
\end{proof}

Let
\[
  K=\F_2[X]/(p_q).
\]
Represent each element by its unique polynomial of degree less than $q$.
The ordered basis is $1,X,\ldots,X^{q-1}$, and
$\lambda:K\to\F_2$ is the constant coefficient functional. In particular,
$\lambda(1)=1$. Arithmetic and equality in this representation are
determined by polynomial arithmetic modulo $p_q$; every nonzero element has
a unique inverse. The construction is therefore an explicit mathematical
family. We do not need a running-time bound for polynomial selection.

Define the affine address space
\begin{equation}\label{eq:address}
 \mathcal A=\{(u,v)\in K^2:\lambda(u)=1\}.
\end{equation}
It has dimension $m$. Its specified chart reads the $q-1$ nonconstant
coefficients of $u$ and all $q$ coefficients of $v$. Put $H=\ker\lambda$;
then the chart identifies its direction space with
$X_0=H\oplus K$, using origin $(1,0)$.
For each $i\in K$, let
\[
 \mathcal A_i=\{(u,iu):\lambda(u)=1\}.
\]
Every $u$ in \eqref{eq:address} is nonzero, so the cells partition
$\mathcal A$: the unique cell containing $(u,v)$ is indexed by $i=v/u$.
Each cell has size $2^{q-1}$ and density $1/N$ in $\mathcal A$.
In the chart it is
\[
  a_i+V_i,\qquad a_i=(0,i),\qquad
  V_i=\{(h,ih):h\in H\}\subseteq X_0.
\]
Write $L_i=V_i^\perp\subseteq X_0^*$.

\begin{lemma}[Annihilator geometry]\label{lem:geometry}
For every $i\in K$, $|L_i|=N$. Every nonzero element of $X_0^*$ belongs
to at most two of the $L_i$.
\end{lemma}
\begin{proof}
The direction $V_i$ has dimension $q-1$, while $X_0$ has dimension $2q-1$.
Thus its annihilator has dimension $q$ and cardinality $N$.

Represent a functional on $H\oplus K$ by a pair $(p,b)$ of linear
functionals on $K$, restricting $p$ to $H$. Two representatives differ
by adding $(\lambda,0)$, since the annihilator of $H$ in $K^*$ is
$\{0,\lambda\}$. Membership in $L_i$ is equivalent to
\begin{equation}\label{eq:annihilator-membership}
  p+b\circ M_i\in\{0,\lambda\},\qquad M_i(h)=ih.
\end{equation}
If $b=0$, this condition makes the original functional zero on $H\oplus K$,
so no nonzero functional of this type belongs to any $L_i$.
If $b\neq0$, the map
\[
  K\longrightarrow K^*,\qquad i\longmapsto b\circ M_i
\]
is linear and injective. Indeed, if $i\neq0$, multiplication by $i$ is
surjective, so $b\circ M_i$ cannot vanish. Domain and codomain both have
cardinality $N$, hence the map is bijective. The two distinct target
functionals $p$ and $p+\lambda$ in
\eqref{eq:annihilator-membership} therefore give exactly two indices $i$.
This proves the asserted upper bound.
\end{proof}

\begin{lemma}[Signed cell coefficients]\label{lem:cell-fourier}
In the specified address chart,
\[
  \wt{\ind_{\mathcal A_i}}(a)=
  \begin{cases}
    N^{-1}\varepsilon_i(a),&a\in L_i,\\
    0,&a\notin L_i,
  \end{cases}
  \qquad \varepsilon_i(a)=(-1)^{a(a_i)}.
\]
Moreover, $\sum_i\ind_{\mathcal A_i}=1$ as functions.
\end{lemma}
\begin{proof}
The coefficient is
$|X_0|^{-1}(-1)^{a(a_i)}\sum_{h\in V_i}(-1)^{a(h)}$.
The sum is $|V_i|$ if $a$ annihilates $V_i$, and zero otherwise by
character orthogonality. The ratio $|V_i|/|X_0|$ is $1/N$.
The final identity follows from the partition property.
\end{proof}

\section{The shared-table function and its short tree}\label{sec:function}

Let $B=\F_2^\ell$, so $|B|=R$. Besides the address $x=(u,v)\in\mathcal A$,
the input has an independent pointer $Y_i\in B$ for every $i\in K$ and an
independent data bit $w_s\in\F_2$ for every $s\in B$. Define
\begin{equation}\label{eq:function}
  f_\ell(x,Y,w)=(-1)^{w_{Y_{v/u}}}.
\end{equation}
The coordinates of $K$, the chart of $\mathcal A$, and the bit order of each
pointer have all been specified. Thus \eqref{eq:function} defines a single
Boolean function for every $\ell$. Its number of input bits is
\[
  m+N\ell+R=4\ell-1+R^2\ell+R.
\]
The same data table is used by every pointer; it is not a separate table for
each address cell.

\begin{proposition}[Short unrestricted tree]\label{prop:short}
There is an explicit parity decision tree computing $f_\ell$ with depth
at most $5\ell$.
\end{proposition}
\begin{proof}
Query the $m$ address bits, which determine $i=v/u$. Query the $\ell$
bits of $Y_i$, obtaining a table location $s$. Finally query $w_s$ and output
$(-1)^{w_s}$. All these queries are coordinate parities, and their total
number is $m+\ell+1=5\ell$.
\end{proof}

\section{Exact spectra after arbitrary table merges}\label{sec:spectra}

Let $\mathcal B=(B_1,\ldots,B_r)$ be any partition of $B$ into nonempty
blocks. Restrict the table by requiring that all $w_s$ with $s\in B_j$
equal a free bit $v_j$. In this current chart, the address, every pointer,
and the $r$ bits $v_1,\ldots,v_r$ remain independent. The actual restricted
function is
\begin{equation}\label{eq:grouped}
 F_{\mathcal B}(x,Y,v)
   =\sum_{j=1}^r H_j(x,Y)(-1)^{v_j},\qquad
 H_j(x,Y)=\sum_{i\in K}\ind_{\mathcal A_i}(x)\ind_{B_j}(Y_i).
\end{equation}
At every $(x,Y)$ exactly one $H_j$ equals one and the rest vanish, so this
formula is Boolean.

For $\beta\in B^*$, put
\begin{equation}\label{eq:block-coeff}
 b_j(\beta)=\frac1R\sum_{s\in B_j}(-1)^{\beta(s)},\qquad
 P_j=\{\beta\neq0:b_j(\beta)\neq0\},\qquad
 p_j=|P_j|,\quad P=\sum_jp_j.
\end{equation}
Here $P$ is a number; the sets of pointer frequencies are $P_j$.

\begin{lemma}[Block-frequency multiplicities]\label{lem:multiplicity}
For all $j$, $b_j(0)=|B_j|/R>0$. If $r\geq2$, then $p_j\geq1$ for every
$j$. For every $\beta\neq0$, the number
$d_\beta=|\{j:\beta\in P_j\}|$ is either zero or at least two.
\end{lemma}
\begin{proof}
The formula at zero is immediate. If $r\geq2$, each $B_j$ is nonempty and
proper. If its nonconstant coefficients all vanished, Fourier inversion
would make $\ind_{B_j}$ a constant function, a contradiction.
The partition identity $\sum_j\ind_{B_j}=1$ implies
$\sum_jb_j(\beta)=0$ for every nonzero $\beta$. Exactly one nonzero summand
cannot have sum zero, proving the last assertion.
\end{proof}

Let
\[
 U=X_0^*\oplus\bigoplus_{i\in K}B^*
\]
be the frequency space of the address and pointers. Write $E_i\beta$ for
the pointer frequency with entry $\beta$ in block $i$ and zero elsewhere.
Let $e_j$ be the $j$th standard basis character on the current data bits.

\begin{lemma}[Current signed spectrum]\label{lem:spectrum}
The support of $H_j$ is exactly the disjoint union
\begin{equation}\label{eq:Tj}
 T_j=\{0\}\;\dot\cup\;
  \{(a,E_i\beta):i\in K,\ a\in L_i,\ \beta\in P_j\}.
\end{equation}
Its coefficient at $0$ is $b_j(0)$, and its coefficient at
$(a,E_i\beta)$ in the second set is
$N^{-1}\varepsilon_i(a)b_j(\beta)$. Consequently,
\begin{equation}\label{eq:S-grouped}
 S(F_{\mathcal B})=\mathop{\dot\bigcup}_{j=1}^r(T_j\times\{e_j\}),
 \qquad |T_j|=1+N^2p_j.
\end{equation}
\end{lemma}
\begin{proof}
Expand $\ind_{B_j}(Y_i)$ in its pointer Fourier basis. Its zero-frequency
term is the same $b_j(0)$ for every $i$, so all zero-pointer contributions
to $H_j$ sum to
\[
 b_j(0)\sum_{i\in K}\ind_{\mathcal A_i}(x)=b_j(0).
\]
This cancels every nonzero pure address coefficient arising from those
terms and leaves only the origin.

For a nonzero pointer frequency $\beta$, the term involving pointer $i$
has frequency $(a,E_i\beta)$ and coefficient
$N^{-1}\varepsilon_i(a)b_j(\beta)$ by
Lemma~\ref{lem:cell-fourier}. Different pairs $(i,\beta)$ with
$\beta\neq0$ yield different pointer frequencies: a nonzero frequency in
one block cannot equal a frequency in another block. Thus there are no
further additions between these terms. The coefficient is nonzero exactly
when $a\in L_i$ and $\beta\in P_j$. This proves \eqref{eq:Tj} with the
stated signs. Each $i$ contributes $Np_j$ elements, and there are $N$
indices $i$, giving $|T_j|=1+N^2p_j$.

Multiplication by $(-1)^{v_j}$ places the entire spectrum of $H_j$ in data
layer $e_j$. These data characters are distinct, so different layers cannot
cancel. This proves \eqref{eq:S-grouped}.
\end{proof}

The origin in $T_j$ is an \emph{inner} frequency. Its full frequency in
$F_{\mathcal B}$ is $(0,e_j)$, which is nonzero. This distinction will
supply the strict advantage in the comparison score.

\begin{corollary}[Initial sparsity]\label{cor:sparsity}
The function $f_\ell$ has exactly $R(1+N^2(R-1))=R^6-R^5+R$ nonzero
Fourier coefficients.
\end{corollary}
\begin{proof}
Initially the blocks are singletons. For a singleton $\{s\}$,
$b_j(\beta)=R^{-1}(-1)^{\beta(s)}$ is nonzero for every $\beta$, so
$p_j=R-1$. Sum \eqref{eq:S-grouped} over the $R$ data layers and use
$N=R^2$.
\end{proof}

\section{Strict dominance of table comparisons}\label{sec:dominance}

All scores in this section concern the actual current function
$F_{\mathcal B}$. For subsets $Q,T\subseteq B^*\setminus\{0\}$, define
\[
 \mathcal T_Q=\{0\}\;\dot\cup\;
   \{(a,E_i\beta):i\in K,\ a\in L_i,\ \beta\in Q\}.
\]
For $z\in U$, write
\[
 I(Q,T;z)=|\mathcal T_Q\cap(\mathcal T_T+z)|
 =|\{u\in\mathcal T_Q:u+z\in\mathcal T_T\}|.
\]
Translation by $z$ is a bijection between the two orientations, so
$I(Q,T;z)=I(T,Q;z)$.

\begin{lemma}[All nonzero inner shifts]\label{lem:cross}
For every $z\neq0$ in $U$,
\begin{equation}\label{eq:cross}
  I(Q,T;z)\leq N(|Q|+|T|).
\end{equation}
For a nonzero pure address shift $z=(a,0)$, more precisely,
\begin{equation}\label{eq:address-cross}
 I(Q,T;(a,0))=N|Q\cap T|\,|\{i:a\in L_i\}|
 \leq2N|Q\cap T|.
\end{equation}
\end{lemma}
\begin{proof}
First suppose $z=(a,\eta)$ has $\eta\neq0$. Choose a pointer coordinate
$(i,t)$ at which $\eta$ is one. If $u\in\mathcal T_Q$ and
$u+z\in\mathcal T_T$, at least one of these two endpoints has coordinate
$(i,t)$ equal to one. Every member of $\mathcal T_Q$ with that coordinate
one is in pointer block $i$, and there are at most $N|Q|$ such members.
Likewise, at most $N|T|$ members of $\mathcal T_T$ have that coordinate one.
The collision set is contained in the union of the first set and the
translate by $z$ of the second set, proving \eqref{eq:cross}. This cover
includes the origin whenever it is an endpoint: the other endpoint then
has the chosen coordinate equal to one. The argument permits any address
component and any number of nonzero pointer blocks.

It remains to consider $z=(a,0)$ with $a\neq0$. The origin cannot be an
endpoint of a collision, because the only zero-pointer element of either
layer is the origin. Both endpoints therefore have the same nonzero
pointer frequency, forcing a common block $i$ and a common
$\beta\in Q\cap T$. Their address frequencies lie in
$L_i\cap(L_i+a)$, which is $L_i$ if $a\in L_i$ and empty otherwise.
Counting gives the equality in \eqref{eq:address-cross}. The incidence
bound in Lemma~\ref{lem:geometry} gives its inequality. Finally,
$2|Q\cap T|\leq|Q|+|T|$, proving \eqref{eq:cross} also in this case.
\end{proof}

\begin{lemma}[Exhaustive data-layer scores]\label{lem:layer-score}
Write a query frequency as $(z,d)$, with $z\in U$ and
$d\in(\F_2^r)^*$. Then
\begin{align}
 C_{F_{\mathcal B}}(z,0)
   &=\sum_{j=1}^r I(P_j,P_j;z),\label{eq:inner-score}\\
 C_{F_{\mathcal B}}(z,e_j+e_h)
   &=2I(P_j,P_h;z)\quad(j\neq h),\label{eq:mixed-score}\\
 C_{F_{\mathcal B}}(z,d)&=0
 \quad\bigl(d\notin\{0\}\cup\{e_j+e_h:j\neq h\}\bigr).
 \label{eq:other-score}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{eq:S-grouped}, the supported data characters are exactly the
$e_j$. A collision from layer $e_j$ to layer $e_h$ requires
$d=e_j+e_h$. If $d=0$, this forces $j=h$, giving
\eqref{eq:inner-score}. If $d\neq0$, it must have ones at exactly two
distinct coordinates $j,h$. Only the orientations $(j,h)$ and $(h,j)$
are then possible. They have equal cardinalities by translation, proving
\eqref{eq:mixed-score}. All other $d$ give no collisions.
\end{proof}

\begin{proposition}[Uniform bound away from pure comparisons]\label{prop:bound}
For every query with nonzero inner part $z$,
\begin{equation}\label{eq:bound}
  C_{F_{\mathcal B}}(z,d)\leq 2NP.
\end{equation}
For $z=0$ and $d$ neither zero nor a sum of two distinct data characters,
the score is zero.
\end{proposition}
\begin{proof}
For $d=0$, Lemmas~\ref{lem:cross} and \ref{lem:layer-score} give
$\sum_j N(2p_j)=2NP$. For $d=e_j+e_h$ with $j\neq h$, they give
$2N(p_j+p_h)\leq2NP$. Every remaining nonzero data component has zero
score by \eqref{eq:other-score}. That same formula proves the final
assertion when $z=0$. These cases exhaust all characters except the
excluded zero query and the pure comparisons $(0,e_j+e_h)$.
\end{proof}

\begin{lemma}[A strictly better pure comparison]\label{lem:strict}
If $2\leq r\leq R$, there are distinct $j,h$ with
\begin{equation}\label{eq:strict}
 C_{F_{\mathcal B}}(0,e_j+e_h)>2NP.
\end{equation}
\end{lemma}
\begin{proof}
The zero inner shift gives
\begin{equation}\label{eq:comparison-score}
 C_{F_{\mathcal B}}(0,e_j+e_h)
   =2\bigl(1+N^2|P_j\cap P_h|\bigr).
\end{equation}
Indeed, $\mathcal T_{P_j}\cap\mathcal T_{P_h}$ contains the origin,
and for each of the $N$ pointer blocks it contains $N$ address frequencies
for each $\beta\in P_j\cap P_h$. The factor two is the two orientations
in \eqref{eq:mixed-score}.

Double-counting the common nonzero pointer frequencies yields
\[
 \sum_{j<h}|P_j\cap P_h|
   =\sum_{\beta\neq0}\binom{d_\beta}{2}
   \geq\frac12\sum_{\beta\neq0}d_\beta
   =\frac P2.
\]
The inequality uses $d_\beta=0$ or $d_\beta\geq2$, from
Lemma~\ref{lem:multiplicity}. There are $r(r-1)/2$ unordered pairs,
so at least one has
\[
 |P_j\cap P_h|\geq\frac{P}{r(r-1)}.
\]
Since $N=R^2\geq r(r-1)$ and $r(r-1)>0$, its score is at least
\[
 2+\frac{2N^2P}{r(r-1)}\geq 2+2NP>2NP.
\]
The contribution of the common inner origin gives the strict inequality.
\end{proof}

\begin{theorem}[All-partition dominance]\label{thm:dominance}
For every partition $\mathcal B$ of $B$ into $2\leq r\leq R$ nonempty
blocks, every maximizing nonzero character for the current function
$F_{\mathcal B}$ is exactly
\[
  (0,e_j+e_h)\qquad\text{for some distinct }j,h.
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:strict} supplies a query whose score is strictly larger than
$2NP$. Proposition~\ref{prop:bound} bounds every nonzero character outside
the displayed set by $2NP$. No such character can maximize. The strictness
also excludes ties between a comparison and any mixed, address, pointer,
or other data query. Ties among the pure comparisons are unrestricted.
\end{proof}

This theorem holds for every table partition. It does not assert that the
spread geometry survives every restriction of the address variables. The
branch used next leaves those variables free, which is exactly the condition
under which the displayed current-function formulas apply.

\section{Every adaptive policy has a long feasible branch}\label{sec:lower}

\begin{lemma}[Exact equality restriction]\label{lem:merge}
If the current partition is $\mathcal B$ and the query is $v_j+v_h$,
the answer zero produces $F_{\mathcal B'}$, where $\mathcal B'$ replaces
$B_j,B_h$ by their union and retains all other blocks.
\end{lemma}
\begin{proof}
The answer says $v_j=v_h$. In \eqref{eq:grouped}, their two terms become
$(H_j+H_h)(-1)^{v_j}$. Since the blocks are disjoint,
$\ind_{B_j}+\ind_{B_h}=\ind_{B_j\cup B_h}$, so $H_j+H_h$ is exactly
the layer associated to the union block. All other terms are unchanged.
The union's pointer coefficient is $b_j(\beta)+b_h(\beta)$, which may
vanish. Its new set of nonzero frequencies is computed from this sum, as
in \eqref{eq:block-coeff}. No projected or uncancelled old support is
substituted for the new one.
\end{proof}

\begin{proposition}[Long zero-table paths]\label{prop:long}
For every maximizing policy for $f_\ell$ and every fixed choice of address
and pointer bits, the run on the input with those inner bits and with
$w_s=0$ for all $s\in B$ has length at least $R$.
\end{proposition}
\begin{proof}
Its finite run exists by Lemma~\ref{lem:termination}. Initially the current
table partition has $R$ singleton blocks. Suppose that $r\geq2$ blocks
remain along the specified input's path. In the canonical current chart,
Theorem~\ref{thm:dominance} forces the policy's query to have intrinsic
character $v_j+v_h$ for some distinct blocks, regardless of the history
or tie choices. The all-zero table satisfies the equality answer. By
Lemma~\ref{lem:merge}, the new domain is precisely that for the partition
with these two blocks merged. Address and pointer variables remain free,
and the number of independent data bits decreases by exactly one.

The domain cannot be a constant leaf at any such stage. For example,
setting every free data bit to zero makes the function $+1$ everywhere
in the inner variables, whereas setting every free data bit to one makes
it $-1$. Both assignments obey the current equality constraints. Thus the
induction continues for $R-1$ comparisons.

After these comparisons the partition has one block, namely $B$. Formula
\eqref{eq:grouped} becomes $F_{\mathcal B}=(-1)^{v_1}$, because its sole
inner layer is identically one. This is still nonconstant, so at least one
additional query is required before the run can reach a constant leaf.
The total length is at least $R$.

To check chart freedom, an arbitrary chart may express the same restricted
ambient query as $v_j+v_h+c$. The specified input then follows answer $c$,
which imposes the same equality. Lemma~\ref{lem:chart} preserves all
maximizers under the coordinate change. In the canonical chart the current
domain consists solely of homogeneous table equalities and contains the
ambient zero input. An ambient linear parity with intrinsic form
$v_j+v_h$ therefore has no constant offset there; any offset in another
chart merely relabels answers. Hence the branch is a branch of the actual
policy run and is realized by the fixed original input. This also explains
why an adaptive choice of chart cannot circumvent the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The function is the explicitly specified Boolean function
\eqref{eq:function}; its dimension and short tree are given in
Section~\ref{sec:function}. Corollary~\ref{cor:sparsity} gives its exact
sparsity. Lemma~\ref{lem:termination} applies to every policy and proves
existence, uniqueness, termination, and correctness of its run.
Proposition~\ref{prop:long} gives the $R$ lower bound on a feasible path
of every such run. It remains to check the numerical comparison.

For $R\geq2$,
\[
 k_\ell-R^5=R^5(R-2)+R\geq0,
 \qquad R^6-k_\ell=R^5-R>0.
\]
Thus
\[
 R^5\leq k_\ell<R^6,
 \qquad k_\ell^{1/6}<R,
 \qquad 5\ell=\log_2(R^5)\leq\log_2 k_\ell.
\]
The lower bound $k_\ell\geq2^{5\ell}$ also proves divergence.
\end{proof}

The final remaining character has singleton support and all nonzero
translation scores equal to zero. A policy is allowed to make additional
queries in this situation. The proof uses only that it cannot stop while
the function remains nonconstant; Lemma~\ref{lem:termination} guarantees
eventual termination even for such zero-score ties.

\section{Lean verification and reproducibility}\label{sec:lean}

The complete mathematical separation is formalized in Lean, including the
current signed spectra, the classification of all maximizing queries,
arbitrary merge sequences, and the operational semantics of every policy.
The development uses normalized rational Walsh coefficients. The declarations
\code{Walsh.realTransform_source_formula} and
\code{Walsh.real_transform_ne_zero} identify their values and support with
the real transform used in this paper. All theorem names below are in the
namespace \code{AdaptiveParity}, except where the additional namespace
\code{ParityTree} or \code{Walsh} is shown.

\paragraph{Main endpoints and statement match.}
The final declarations are
\begin{quote}\small
\code{AdaptiveParity.polynomial_family_separation}\\
\code{AdaptiveParity.polynomial_infinite_separation}.
\end{quote}
The first quantifies over every positive integer $\ell$ and over every
\code{MaxPolicy} for the specified \code{polynomialFunction}. It asserts
Booleanity, the exact sparsity formula, nonemptiness of the policy class,
the policy run's greedy property and correctness, finite depth, a feasible
path longer than $k^{1/6}$, and an unrestricted tree of depth at most
$\log_2 k$. The second assembles the infinite-family statement and
diverging sparsity. The sharper intermediate path bound $2^\ell$ is
\code{representationGreedy_zero_table_path}; the explicit short tree and
its $5\ell$ bound are used in \code{representation_separation}.

\begin{center}
\small
\begin{tabular}{@{}p{0.29\textwidth}p{0.64\textwidth}@{}}
\toprule
Paper statement & Principal formal component\\
\midrule
Specified polynomial field & \code{binary_test_iff_irreducible},
\code{explicitPolynomial_first}, \code{polynomialCoordinates_coefficient},
\code{polynomialCoordinates_reconstruct}\\[2pt]
Function and input dimension & \code{polynomial_function_formula},
\code{polynomial_input_dimension}\\[2pt]
Current spectra and dominance & \code{SpreadSpectrum.lean},
\code{LayerCollision.lean}, \code{AllQueryScores.lean},
\code{representation_current_maximizer}\\[2pt]
Every operational policy & \code{ParityTree.policy_unroll},
\code{ParityTree.policyTree_unique},
\code{ParityTree.policyRun_greedy}\\[2pt]
Feasible lower-bound path & \code{representationGreedy_zero_table_path}\\[2pt]
Complete separation & \code{polynomial_family_separation},\newline
\code{polynomial_infinite_separation}\\
\bottomrule
\end{tabular}
\end{center}

The representation layer first proves the geometry and separation for any
finite field with specified binary coordinates. The final instance is the
quotient by the least-code irreducible polynomial, with its canonical power
basis. The coordinate and reconstruction identities ensure that this is
the representation in Section~\ref{sec:field}, rather than an unspecified
choice of a field basis. Polynomial selection is an executable finite
coefficient test. The semantic quotient implementation and several existence
constructions in the proof library are noncomputable Lean definitions;
the theorem does not assert a compiled end-to-end evaluator or a formal
machine-model running-time bound.

\paragraph{Pins and recorded checks.}
The toolchain is \code{leanprover/lean4:v4.27.0}; the mathlib commit is
\begin{center}\small
\code{a3a10db0e9d66acbebf76c5e6a135066525ac900}.
\end{center}
The accepted source-only reproduction rebuilt all 42 authored modules
and recorded 408 transitive axiom queries, including the main endpoints.
The only reported axioms were \code{propext}, \code{Classical.choice},
and \code{Quot.sound}, or no axioms for some declarations. There are no
\code{sorry} or \code{admit} gaps, newly postulated mathematical axioms,
native-computation proof axioms, or external certificate premises in the
accepted result. Precompiled objects for the pinned dependencies were reused;
the dependency library itself was not rebuilt in that reproduction. A separate
two-input implementation smoke test is not used as a premise of the theorem.

\paragraph{Artifact layout and commands.}
In the associated research repository the preserved proof development is under
\artifactroot, with Lean sources in \path{lean/}. From that research
directory the recorded verification commands are
\begin{verbatim}
python3 lean/clean_build_checkpoint5.py
python3 lean/source_integrity.py 5
\end{verbatim}
The first rebuilds the authored modules in dependency order and checks the
axiom output; the second audits source and dependency integrity. These
historical scripts use host-specific compiler and dependency-cache locations.
For a different installation, those location settings must be pointed to the
same pinned toolchain and packages. They are not additional mathematical
assumptions. The saved \path{lean/lean-toolchain}, verification metadata,
and dependency manifest entries record the exact versions.

The principal saved outputs are
\path{lean/clean-build-checkpoint5.json},
\path{lean/AuditCheckpoint5-verification.log}, and
\path{lean/axiom-summary-checkpoint5.json}.
The statement audit is \path{PARENT_FINAL_STATEMENT_AUDIT.txt}, and final
acceptance is recorded in \path{PARENT_ACCEPTANCE.json}. A separate
source-only reproduction is recorded at the repository-relative path
\path{research/three-more-tcs-2026-10-14/parent-experiments/parity-reproduction/20261014T112415Z/PARENT_REPRODUCTION.json}.
The paper's \path{PAPER_AUDIT.json} lists source hashes, the correspondence
between its claims and these formal declarations, and citation evidence.

\section{Scope of the separation}

The obstruction depends on three features acting together. The spread
partition keeps nonzero address-direction incidence at most two. Independent
pointers place each cell's nonconstant frequencies in a distinct block.
The shared table makes equality answers merge arbitrary subsets of the
pointer alphabet, whose indicator coefficients still sum to zero at each
nonzero frequency. This last identity supplies a better comparison at every
stage, even when individual coefficients disappear under merging.

The conclusion is a worst-case depth separation for maximum current
support-overlap. The construction has a logarithmic-depth unrestricted tree,
so it gives no lower bound against the XOR log-rank conjecture. It also says
nothing against rules based on coefficient magnitudes, look-ahead, or other
query objectives. Its adaptive quantifier is precise: every permitted policy
has a long realized branch, and every partition reached along that branch
is covered by the same signed-spectrum and strict-dominance proof.

\end{document}